\documentclass[11pt]{amsart}

\usepackage[margin=1.4in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{url}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem*{remark*}{Remark}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathcal{E}}

\title[Consecutive divisors of Fibonacci-polynomial sums]
{Consecutive divisors of sums of Fibonacci polynomials:
a Luca--Marques analogue in finite-field polynomial rings}

\author[Scott Duke Kominers]{Scott Duke Kominers}
\address{Harvard Business School; Department of Economics and Center of
Mathematical Sciences and Applications, Harvard University; and a16z
Frontier Research}
\email{kominers@fas.harvard.edu}

\thanks{I used LLMs to assist with computations and analysis in the preparation
of this article, particularly GPT-5.5 Pro and Claude 4.7 Opus (accessed
in part via Poe with the support of Quora, where I am an advisor).
The problem, methods, and final written form are my own, and of course
any errors remain my responsibility. I thank the referee for a careful reading
and for suggesting the question that led to Corollary~\ref{cor:triples}.
This work was conducted while I was visiting the Technological Innovation,
Entrepreneurship, and Strategic Management (TIES) Group at the MIT Sloan
School of Management; I greatly appreciate their hospitality.}

\dedicatory{To the memory of Florian Luca}


\begin{document}

\begin{abstract}
For every prime power \(q\) with \(\gcd(q,6)=1\), we construct infinitely many
pairs of consecutive monic polynomials in \(\Fq[T]\) whose product divides
the Fibonacci-polynomial sum with upper index one less than their common
norm. This gives a function-field counterpart of the divisibility condition
in the Luca--Marques theorem on consecutive integral arithmetic means of
Fibonacci numbers. A short extension of the construction gives infinitely
many triples of consecutive monic polynomials with the same property.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:introduction}

Answering a question of Fatehizadeh and
Yaqubi~\cite{fatehizadeh-yaqubi-2022}, Luca and
Marques~\cite{luca-marques-2025} proved that there are infinitely many
positive integers \(n\) for which both
\[
\frac{1}{n}\sum_{j=1}^{n}F_j
\qquad\text{and}\qquad
\frac{1}{n+1}\sum_{j=1}^{n+1}F_j
\]
are integers, where \(F_n\) denotes the Fibonacci sequence, with \(F_0=0\)
and \(F_1=1\).\footnote{Flynn-Connolly~\cite{flynn-connolly-2025}
proves related results.}
Since \(\sum_{j=1}^{n}F_j=F_{n+2}-1\), the Luca--Marques result
equivalently asserts that
\[
n\mid F_{n+2}-1,
\qquad
n+1\mid F_{n+3}-1
\]
for infinitely many \(n\).

This note proves a norm-indexed polynomial analogue over finite fields.
Consecutive nonconstant monic polynomials have the same degree, so the
analogue uses a common summation index. Fix a prime power \(q\) with
\(\gcd(q,6)=1\). In \(\Fq[T]\), define the Fibonacci-polynomial sequence
\[
G_0(T)=0,\qquad G_1(T)=1,\qquad
G_n(T)=TG_{n-1}(T)+G_{n-2}(T)\qquad(n\geq 2),
\]
and its Lucas companion
\[
L_0(T)=2,\qquad L_1(T)=T,\qquad
L_n(T)=TL_{n-1}(T)+L_{n-2}(T)\qquad(n\geq 2).
\]
We suppress the argument \(T\) and write simply \(G_n\) and \(L_n\) when
doing so will not introduce confusion.

For a nonzero polynomial \(A\in\Fq[T]\), put \(|A|=q^{\deg A}\).
For \(N\geq 0\), set
\[
\E_N(T):=G_{N+1}(T)+G_N(T)-1.
\]
The recurrence defining \(G_j\) gives
\[
TG_j=G_{j+1}-G_{j-1}\qquad(j\geq 1),
\]
and hence, with the empty-sum convention,
\[
\E_N(T)=T\sum_{j=1}^{N}G_j(T)\qquad(N\geq 0).
\]

We say that a nonzero polynomial \(A\in\Fq[T]\) is
\emph{norm-Fibonacci-summable} if \(\gcd(A,T)=1\) and
\(A\mid \E_{|A|-1}(T)\).
Since \(\E_N=T\sum_{j=1}^{N}G_j(T)\), the coprimality condition
\(\gcd(A,T)=1\) makes the second condition equivalent to
\[
A\mid \sum_{j=1}^{|A|-1}G_j(T).
\]

Our main result is the following explicit construction.

\begin{theorem}
\label{thm:main}
Let \(q\) be a prime power with \(\gcd(q,6)=1\). For every integer
\(a\geq 1\), set \(k=2^a\) and \(B=L_{2k}\). Then \(B\) and \(B+1\)
are monic of degree \(2k\) and norm-Fibonacci-summable over \(\Fq[T]\).
More precisely, \(B+1=G_{3k}/G_k\), and, with \(N=q^{2k}-1\),
\[
B(B+1)\mid \sum_{j=1}^{N}G_j(T).
\]
In particular, there are infinitely many such monic polynomials \(B\).
\end{theorem}

Corollary~\ref{cor:triples} extends the construction to three consecutive
monic polynomials, answering a question suggested by the referee.

The proof of Theorem~\ref{thm:main} separates into two elementary parts.
The polynomial part is a period-doubling lemma: if a polynomial divides
\(G_r\) with \(r\) even, then it divides \(\E_N\) whenever \(2r\mid N\).
The integer part is the simple observation that, for \(k=2^a\), the
hypothesis \(\gcd(q,6)=1\) implies
\[
24k\mid q^{2k}-1.
\]
Together the preceding facts force the required divisibilities for
\[
B=L_{2k}
\qquad\text{and}\qquad
B+1=\frac{G_{3k}}{G_k}.
\]

\section{Preliminaries}
\label{sec:preliminaries}

All polynomial divisibilities and congruences in what follows are taken in
\(\Fq[T]\). Integer divisibilities, such as \(24k\mid q^{2k}-1\), are taken
in \(\Z\). Congruences between matrices are understood entrywise.

A direct induction shows that \(G_n\) is monic of degree \(n-1\) for
\(n\geq 1\), and that \(L_n\) is monic of degree \(n\) for \(n\geq 1\).

Set
\[
M=
\begin{pmatrix}
T&1\\
1&0
\end{pmatrix}
\in \mathrm{GL}_2(\Fq[T]).
\]
Then
\[
M^n=
\begin{pmatrix}
G_{n+1}&G_n\\
G_n&G_{n-1}
\end{pmatrix}
\qquad(n\geq 1).
\]
Taking determinants gives Cassini's identity
\[
G_{n+1}G_{n-1}-G_n^2=(-1)^n.
\]

In a splitting field of \(X^2-TX-1\) over \(\Fq(T)\), let \(\alpha\) and
\(\beta\) be the two roots. Then
\[
\alpha+\beta=T,
\qquad
\alpha\beta=-1,
\qquad
\beta=-\alpha^{-1}.
\]
The discriminant \(T^2+4\) is nonzero, so the roots are distinct.
The standard Binet formulas give
\[
G_n=\frac{\alpha^n-\beta^n}{\alpha-\beta},
\qquad
L_n=\alpha^n+\beta^n.
\]
Thus
\[
G_{2m}=G_mL_m.
\]
Also, for \(k\geq 1\), the identity \(x^3-y^3=(x-y)(x^2+xy+y^2)\) gives
\[
G_{3k}
=
G_k\left(\alpha^{2k}+(\alpha\beta)^k+\beta^{2k}\right).
\]
Hence \(G_k\mid G_{3k}\), and
\[
\frac{G_{3k}}{G_k}
=
\alpha^{2k}+(\alpha\beta)^k+\beta^{2k}
=
L_{2k}+(-1)^k.
\]
For even \(k\), this becomes
\[
\frac{G_{3k}}{G_k}=L_{2k}+1.
\]

Henceforth, for even \(k\), set
\[
B_k:=L_{2k},
\qquad
C_k:=B_k+1=\frac{G_{3k}}{G_k}.
\]
Both \(B_k\) and \(C_k\) are monic of degree \(2k\). Also, evaluating the
Lucas recurrence at \(T=0\) gives
\[
B_k(0)=L_{2k}(0)=2,
\qquad
C_k(0)=3.
\]
Because \(\gcd(q,6)=1\), both constants are nonzero in \(\Fq\). Therefore
\[
\gcd(B_k,T)=\gcd(C_k,T)=1.
\]
Moreover,
\[
|B_k|-1=|C_k|-1=q^{2k}-1.
\]

\section{A period-doubling lemma}
\label{sec:period-doubling}

\begin{lemma}
\label{lem:period-doubling}
Let \(H\in\Fq[T]\) be nonzero, and let \(r\) be a positive even integer.
If \(H\mid G_r\), then
\[
M^{2r}\equiv I\pmod{H}.
\]
Consequently, for every positive integer \(N\) with \(2r\mid N\), we have
\[
H\mid \E_N.
\]
\end{lemma}

\begin{proof}
Since \(H\mid G_r\) and \(G_{r+1}-G_{r-1}=TG_r\), the matrix formula
gives
\[
M^r\equiv
\begin{pmatrix}
G_{r+1}&0\\
0&G_{r-1}
\end{pmatrix}
\equiv G_{r+1}I\pmod{H}.
\]
Taking determinants and using that \(r\) is even, we obtain
\[
G_{r+1}^2\equiv \det(M^r)=(-1)^r=1\pmod{H}.
\]
Squaring the matrix congruence therefore gives
\(M^{2r}\equiv I\pmod{H}\).
If \(2r\mid N\), then \(M^N\equiv I\pmod{H}\). Its entries yield
\(G_N\equiv 0\pmod{H}\) and \(G_{N+1}\equiv 1\pmod{H}\), so
\[
\E_N=G_{N+1}+G_N-1\equiv 0\pmod{H}.\qedhere
\]
\end{proof}

\begin{remark*}
The factor of \(2\) in Lemma~\ref{lem:period-doubling} cannot in general
be omitted. For example, let \(H=T^2+2\) and \(r=4\). Then \(G_4=TH\),
while \(G_5=T^4+3T^2+1\equiv -1\pmod{H}\). Thus
\(M^4\equiv -I\pmod{H}\) and
\(\E_4\equiv -2\not\equiv 0\pmod{H}\), since the characteristic is odd.
\end{remark*}

\section{An elementary integer input}
\label{sec:integer-input}

\begin{lemma}
\label{lem:powers-of-two}
Let \(q\) be a prime power with \(\gcd(q,6)=1\). If \(a\geq 1\) and
\(k=2^a\), then
\[
24k\mid q^{2k}-1.
\]
\end{lemma}

\begin{proof}
Since \(q\) is odd, \(q^2\equiv 1\pmod{8}\).
If \(x\equiv 1\pmod{2^m}\) with \(m\geq 3\), writing \(x=1+2^mu\) gives
\[
x^2-1=2^{m+1}u+2^{2m}u^2\equiv 0\pmod{2^{m+1}}.
\]
Starting from \(q^2\equiv 1\pmod{8}\) and iterating the preceding
observation \(a\) times, we obtain
\[
q^{2k}=(q^2)^{2^a}\equiv 1\pmod{2^{a+3}}.
\]
Also, \(3\nmid q\) gives \(q^2\equiv 1\pmod{3}\), and hence
\(q^{2k}\equiv 1\pmod{3}\). Since \(3\) and \(2^{a+3}\) are coprime,
\[
24k=3\cdot 2^{a+3}\mid q^{2k}-1.\qedhere
\]
\end{proof}

\section{A sufficient criterion}
\label{sec:sufficient-criterion}

\begin{proposition}
\label{prop:sufficient-criterion}
Let \(q\) be a prime power with \(\gcd(q,6)=1\), and let \(k\) be an even
positive integer such that \(24k\mid q^{2k}-1\). Set
\[
B_k=L_{2k},
\qquad
C_k=B_k+1=\frac{G_{3k}}{G_k}.
\]
Then \(B_k\) and \(C_k\) are norm-Fibonacci-summable. More precisely,
with \(N=q^{2k}-1\), we have
\[
B_kC_k\mid \sum_{j=1}^{N}G_j(T).
\]
\end{proposition}

\begin{proof}
As noted in Section~\ref{sec:preliminaries}, both \(B_k\) and \(C_k\) are
monic of degree \(2k\) and coprime to \(T\), so their common norm minus
\(1\) is \(N=q^{2k}-1\). The identities
\[
C_k=\frac{G_{3k}}{G_k},
\qquad
G_{4k}=G_{2k}B_k
\]
show that \(C_k\mid G_{3k}\) and \(B_k\mid G_{4k}\).
Since \(k\) is even, Lemma~\ref{lem:period-doubling} applies with
\(r=3k\) and \(r=4k\), respectively. Both \(6k\) and \(8k\) divide
\(24k\), which by hypothesis divides \(N\). Consequently,
\(C_k\mid \E_N\) and \(B_k\mid \E_N\).

Because \(C_k=B_k+1\), the polynomials \(B_k\) and \(C_k\) are coprime.
Their product is also coprime to \(T\). Cancelling \(T\) from
\(\E_N=T\sum_{j=1}^{N}G_j(T)\) therefore gives the required divisibility.
\end{proof}

\section{Proof of \texorpdfstring{Theorem~\ref{thm:main}}{the main theorem}}
\label{sec:proof-main}

\begin{proof}
Let \(a\geq 1\) and \(k=2^a\). Then \(k\) is even, and
Lemma~\ref{lem:powers-of-two} gives \(24k\mid q^{2k}-1\).
Proposition~\ref{prop:sufficient-criterion} therefore applies to
\(B=L_{2k}\) and \(B+1=G_{3k}/G_k\), proving the asserted divisibility
and norm-Fibonacci-summability. Finally, \(\deg B=2k=2^{a+1}\) tends to
infinity with \(a\), so these polynomials are distinct.
\end{proof}

\section{An example: \texorpdfstring{\(q=5\), \(k=2\)}{q=5, k=2}}
\label{sec:example}

Let \(q=5\) and \(a=1\), so \(k=2\). Then \(N=5^4-1=624\), and
\(24k=48\mid 624\). The construction gives
\[
B_2=L_4=T^4+4T^2+2,
\qquad
B_2+1=T^4+4T^2+3=\frac{G_6}{G_2}
\]
in \(\mathbb{F}_5[T]\). Since \(B_2\mid G_8\) and \(B_2+1\mid G_6\),
and since \(16\mid 624\) and \(12\mid 624\),
Lemma~\ref{lem:period-doubling} shows that both factors divide
\(\E_{624}\). They are coprime to each other and to \(T\), so their
product satisfies
\[
B_2(B_2+1)=T^8+3T^6+T^4+1
\mid \sum_{j=1}^{624}G_j(T).
\]

\section{Remarks}
\label{sec:remarks}

The identity \(G_{3k}/G_k=L_{2k}+1\) produces the consecutive pair
before any congruence argument is made. The period-doubling lemma then
reduces the proof to the integer-divisibility condition
\[
\operatorname{lcm}(6k,8k)=24k\mid q^{2k}-1.
\]
No primitive-divisor theorem is needed.
Proposition~\ref{prop:sufficient-criterion} also applies to any other
even positive integer \(k\) satisfying the divisibility condition; the
choice \(k=2^a\) gives a uniform elementary infinite family for every
\(q\) with \(\gcd(q,6)=1\).

The hypothesis \(\gcd(q,6)=1\) supplies both the congruences
\(q^2\equiv 1\pmod{8}\) and \(q^2\equiv 1\pmod{3}\) used in
Lemma~\ref{lem:powers-of-two}. It also ensures that the constant terms
\(B_k(0)=2\) and \((B_k+1)(0)=3\) are nonzero, allowing cancellation
of \(T\). In characteristics \(2\) or \(3\), both the coprimality
condition and the period-forcing argument would require modification.

The choice of the index \(|A|-1\), rather than \(|A|\), is not merely
an artifact of the construction. Appendix~\ref{app:shifted-index}
shows that, for \(q\) odd and \(d\geq 1\), the polynomial
\(\sum_{j=1}^{q^d}G_j\) has no divisor of degree \(d\).
In particular, no polynomial \(A\in\Fq[T]\) of degree \(d\) and coprime
to \(T\) can satisfy
\[
A\mid \E_{|A|}.
\]

The referee suggested considering three consecutive monic polynomials,
in analogy with the question Luca and
Marques~\cite[p.~510]{luca-marques-2025} pose regarding the possibility
of achieving three consecutive integral arithmetic means.
While the Luca--Marques question remains open for the Fibonacci numbers,
our argument yields a positive answer to the analogous question for
Fibonacci polynomials. In fact, shifting our construction by \(-1\)
gives an affirmative answer at the same norm-indexed upper limit.

\begin{corollary}
\label{cor:triples}
Let \(q\) be a prime power with \(\gcd(q,6)=1\). For every integer
\(a\geq 1\), set \(k=2^a\) and \(B=L_{2k}-1\). Then \(B\), \(B+1\),
and \(B+2\) are monic of degree \(2k\) and norm-Fibonacci-summable, and
\[
B(B+1)(B+2)\mid \sum_{j=1}^{q^{2k}-1}G_j(T);
\]
in particular, we have infinitely many such triples.
\end{corollary}

\begin{proof}
Put \(N=q^{2k}-1\). Theorem~\ref{thm:main} shows that
\((B+1)(B+2)\mid \sum_{j=1}^{N}G_j(T)\). For even \(k\), the Binet
formulas give
\[
L_{3k}
=
L_k\bigl(L_{2k}-(-1)^k\bigr)
=
L_k(L_{2k}-1)
=
L_kB.
\]
Hence \(B\mid L_{3k}\mid G_{6k}\). Since \(12k\mid N\) by
Lemma~\ref{lem:powers-of-two}, Lemma~\ref{lem:period-doubling} with
\(r=6k\) gives \(B\mid \E_N\). Moreover, \(B(0)=1\), so \(B\) is
coprime to \(T\) and therefore divides \(\sum_{j=1}^{N}G_j(T)\).
The three polynomials are pairwise coprime, because their differences
are \(1\) or \(2\) and the characteristic is odd. Their product thus
divides the sum. Finally, all three have degree \(2k\), which tends to
infinity with \(a\).
\end{proof}

\appendix

\section{A shifted-index obstruction}
\label{app:shifted-index}

For \(N\geq 1\), write
\[
S_N(T)=\sum_{j=1}^{N}G_j(T).
\]

\begin{proposition}
\label{prop:shifted-index-obstruction}
Assume that \(q\) is odd. Let \(d\geq 1\), and put \(Q=q^d\). Then
\(S_Q\) has no divisor of degree \(d\) in \(\Fq[T]\). Consequently, no
polynomial \(A\in\Fq[T]\) with \(\deg A=d\) and \(\gcd(A,T)=1\)
satisfies
\[
A\mid \E_{|A|}.
\]
\end{proposition}

\begin{proof}
The key point is that every root of \(S_Q\) lies in
\(\mathbb{F}_{q^{2d}}\), but no root lies in \(\mathbb{F}_{q^d}\).
We first prove this root-field statement, and then translate it into
a degree obstruction.

Put
\[
D=T^2+4,
\qquad
h=\frac{Q-1}{2}.
\]
Let \(\alpha\) and \(\beta\) be the roots of \(X^2-TX-1\) in a splitting
field over \(\Fq(T)\). Since \(Q\) is a power of
\(\operatorname{char}(\Fq)\), the \(Q\)-power map is Frobenius.
Hence the Binet formulas give
\[
G_Q
=
\frac{\alpha^Q-\beta^Q}{\alpha-\beta}
=
\frac{(\alpha-\beta)^Q}{\alpha-\beta}
=
(\alpha-\beta)^{Q-1}
=
D^h,
\]
and
\[
L_Q=\alpha^Q+\beta^Q=(\alpha+\beta)^Q=T^Q.
\]
The identity
\[
2G_{n+1}=L_n+TG_n
\]
therefore gives
\[
G_{Q+1}=\frac{T^Q+TD^h}{2}.
\]
Also, summing \(TG_j=G_{j+1}-G_{j-1}\) from \(j=1\) to \(Q\) gives
\[
TS_Q=G_{Q+1}+G_Q-1.
\]
Combining these identities, we obtain
\begin{equation}
\label{eq:shifted-index-sum}
TS_Q=\frac{T^Q+(T+2)D^h-2}{2}.
\end{equation}

At \(T=0\), the recurrence gives \(G_{2m}(0)=0\) and
\(G_{2m+1}(0)=1\). Since \(Q\) is odd, direct summation gives
\[
S_Q(0)=\sum_{m=0}^{(Q-1)/2}1=\frac{Q+1}{2}=\frac{1}{2}
\]
in \(\Fq\), because the characteristic divides \(Q\).
Thus \(T\nmid S_Q\).

Now let \(P\) be an irreducible factor of \(S_Q\), put \(r=\deg P\),
and let \(\theta\in\overline{\Fq}\) be a root of \(P\).
Since \(T\nmid S_Q\), we have \(\theta\neq 0\). Set
\[
\delta=\theta^2+4,
\qquad
u=\delta^h.
\]
Evaluating \eqref{eq:shifted-index-sum} at \(T=\theta\) gives
\begin{equation}
\label{eq:shifted-index-root}
\theta^Q+(\theta+2)u-2=0.
\end{equation}

We first rule out \(\delta=0\). If \(\delta=0\), then \(u=0\), and
\eqref{eq:shifted-index-root} gives \(\theta^Q=2\).
Squaring and using \(\theta^2=-4\), we obtain
\[
4=\theta^{2Q}=(-4)^Q=-4,
\]
which is impossible because \(q\) is odd. Therefore \(\delta\neq 0\).

Since \(\delta\neq 0\), we have
\[
u^2
=
\delta^{Q-1}
=
\frac{\delta^Q}{\delta}
=
\frac{\theta^{2Q}+4}{\theta^2+4}.
\]
Using \(\theta^Q=2-(\theta+2)u\) from
\eqref{eq:shifted-index-root}, this becomes
\[
(\theta^2+4)u^2
=
(2-(\theta+2)u)^2+4.
\]
After simplification,
\[
0
=
4\bigl(\theta u^2-(\theta+2)u+2\bigr)
=
4(u-1)(\theta u-2).
\]
Since \(q\) is odd, either \(u=1\) or \(\theta u=2\).
The root equation \eqref{eq:shifted-index-root} therefore yields
\[
\theta^Q=
\begin{cases}
-\theta, & \text{if } u=1,\\[2pt]
-4/\theta, & \text{if } \theta u=2.
\end{cases}
\]

Applying the \(Q\)-power map once more gives \(\theta^{Q^2}=\theta\).
Indeed, the two alternatives give, respectively,
\[
\theta^{Q^2}=(-\theta)^Q=-\theta^Q=\theta,
\qquad
\theta^{Q^2}=\left(-\frac{4}{\theta}\right)^Q
=-\frac{4}{\theta^Q}=\theta.
\]
Thus \(\theta\in\mathbb{F}_{q^{2d}}\).
On the other hand, if \(\theta^Q=\theta\), the first alternative would
imply \(\theta=0\), and the second would imply \(\theta^2=-4\).
Both have been excluded. Consequently,
\[
\theta\in\mathbb{F}_{q^{2d}}\setminus\mathbb{F}_{q^d}.
\]

Since \(\theta\) has degree \(r\) over \(\Fq\), the standard finite-field
criterion gives
\[
r\mid 2d
\qquad\text{but}\qquad
r\nmid d.
\]

Write \(d=2^\nu d_0\), where \(d_0\) is odd.
If \(r\mid 2d\) but \(r\nmid d\), then \(2^{\nu+1}\mid r\).
Hence every irreducible factor of \(S_Q\) has degree divisible by
\(2^{\nu+1}\). It follows that the degree of every divisor of \(S_Q\),
including those with repeated irreducible factors, is divisible by
\(2^{\nu+1}\). But \(d=2^\nu d_0\) is not divisible by \(2^{\nu+1}\).
Therefore \(S_Q\) has no divisor of degree \(d\).

For the final assertion, let \(A\in\Fq[T]\) have degree \(d\) and
satisfy \(\gcd(A,T)=1\). Then \(|A|=q^d=Q\) and
\(\E_{|A|}=\E_Q=TS_Q\).
If \(A\mid \E_Q\), then \(A\mid TS_Q\). Since \(\gcd(A,T)=1\), this
would imply \(A\mid S_Q\), contradicting the first part of the
proposition.
\end{proof}

\end{document}